\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,microtype,booktabs,enumitem}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks,pdfauthor={}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\DeclareMathOperator{\rk}{rank}

\newcommand{\gen}[1]{\langle #1\rangle}
\thanks{This paper and the accompanying Lean code were written by Claude Opus 5.6, an AI model developed by Anthropic. The result has not been peer reviewed.}
\date{December 2026}
\title[Closed normal subgroups of free profinite groups]{Closed normal subgroups of free profinite groups\\ of finite and countable rank}
\begin{document}
\begin{abstract}
Let $n\ge2$. We prove that every closed normal subgroup of the free profinite group of countable rank is isomorphic, as a topological group, to a closed normal subgroup of the free profinite group of rank $n$. This gives an affirmative answer, for closed subgroups, to a question of O.~V.~Mel'nikov, which is Problem~6.32 of the Kourovka Notebook. The proof combines a characterization of these subgroups by their finite simple quotients, in the spirit of Mel'nikov's work, with a construction of closed normal subgroups of finite rank free profinite groups that have prescribed finite simple quotients. The proof has been formalized in Lean~4 with only mathlib and Tau Ceti as dependencies. The formalization assumes one known theorem, that every finite simple group is generated by two elements, whose proof uses the classification of finite simple groups. Axiom has since published a proof of it in Lean. After this proof was completed and posted, we learned of an earlier preprint of A.~Henriksson that contains the same theorem, with a similar construction.
\end{abstract}
\maketitle

\section{Introduction}

For $n\ge1$ let $F_n$ denote the free profinite group of rank $n$, and let $F_\omega$ denote the free profinite group of countable rank, that is, the free profinite group on a countably infinite set converging to $1$. In contrast to the situation for abstract free groups, closed normal subgroups of free profinite groups need not be free, and they represent a large variety of isomorphism types. O.~V.~Mel'nikov \cite{Mel} studied these types in detail. He asked whether passing from countable to finite rank reduces the supply of normal subgroups. His question appears as Problem~6.32 in the Kourovka Notebook \cite{Kou}:
\begin{quote}
Let $F_n$ be the free profinite group of finite rank $n>1$. Is it true that for each normal subgroup $N$ of the free profinite group of countable rank, there exists a normal subgroup of $F_n$ isomorphic to $N$?
\end{quote}
The problem is listed without comment in the most recent edition (version~52, December 2026). A preprint of A.~Henriksson \cite{Hen}, dated 8 December 2026, contains the same theorem as this paper, for closed subgroups. We posted an earlier version of this paper on 26 December 2026 as \texttt{hexagon:2612.08644}, without knowing of that preprint, and withdrew it when we found the preprint. This version replaces it. The proof given here has been formalized in Lean.

\begin{maintheorem}\label{main}
Let $n\ge2$. Every closed normal subgroup of $F_\omega$ is isomorphic, as a topological group, to a closed normal subgroup of $F_n$.
\end{maintheorem}

The Notebook does not state explicitly that subgroups are assumed to be closed. We read it this way because Mel'nikov does: in \cite{Mel}, where subgroups are closed unless otherwise stated (p.~2), he poses essentially this question for free pro-$\Delta$-groups (Question~1, p.~19). Since $F_\omega$ also has normal subgroups that are not closed, Theorem~\ref{main} does not cover the most general reading of the question.

\subsection*{Outline of the proof}
For a profinite group $G$ and a finite simple group $S$, we ask for which $k$ the power $S^k$ is a quotient of $G$. The proof rests on the principle, due to Mel'nikov, that a closed normal subgroup of a free profinite group is determined by these data. For our purposes we need a version in which the two subgroups may lie in free profinite groups of different ranks. This is Proposition~\ref{iso}. It applies to all closed normal subgroups of $F_\omega$, and to those of infinite index in $F_n$.

It is therefore enough to find, for a given closed normal subgroup $N$ of $F_\omega$, a closed normal subgroup $P$ of infinite index in $F_n$ such that $N$ and $P$ have the same quotients of the form $S^k$. If $S$ is cyclic of prime order $p$, then either all powers of $S$ are quotients of $N$, or only the trivial one is (Lemma~\ref{rp}). So for these $S$ it suffices to compare the quotients of order $p$.

To construct $P$, we start with the closed normal subgroup $M$ of $F_n$ that is generated by one element of a basis. Using wreath products $S\wr C_k$, we show in Section~\ref{blocksec} that $M$ has every $S^k$ with $S$ nonabelian as a quotient, with a kernel that is normal in $F_n$. In Section~\ref{realsec} we select those quotients of $M$ that are needed for $N$, and take for $P$ a closed normal subgroup of $F_n$ that is minimal among the subgroups of $M$ with the same image as $M$ in the product of the selected quotients. By minimality, $P$ has no other simple quotients than the selected ones.

\subsection*{Relation to earlier work}
Theorem~\ref{main} is the main theorem of Henriksson's preprint \cite{Hen}, and the two proofs are similar. Both compare the multiplicities of the nonabelian simple quotients and the primes that occur among the cyclic ones, realize the powers $S^k$ with $S$ nonabelian by cyclic shifts of the coordinates twisted by one of two generators of $S$, and pass to a minimal closed normal subgroup. Henriksson takes the comparison from Mel'nikov's classification, whereas we prove the version that we need. The preprint has no Lean formalization.

For a finite simple group $S$, the \emph{$S$-rank} of a profinite group is the number of factors in its largest quotient that is a direct power of $S$. If this number is finite, it is the largest $k$ for which $S^k$ is a quotient, and otherwise $S^k$ is a quotient for every $k$. Mel'nikov \cite[Theorem~3.1]{Mel} proved that two closed normal subgroups of a free profinite group of infinite rank are isomorphic if they have the same $S$-rank for every $S$. Proposition~\ref{iso} extends the countable case. For an account of this circle of ideas we refer to the book of Ribes and Zalesskii \cite[Sections~8.5 and~8.6]{RZ}, where results of the type of Lemma~\ref{rp} and Proposition~\ref{iso} can be found, and to \cite[Theorem~2.7]{PSZ} for a description of the profinite groups that are isomorphic to normal subgroups of $F_\omega$.

Before Henriksson's preprint, the closest to our realization result that we know of is the work of Lucchini \cite{Luc}, who studied closed normal subgroups of prescribed $S$-rank in free pro-$\mathcal S$ groups of finite rank. He answers a question of Fireman \cite{Fir}, which he calls Mel'nikov's problem; Mel'nikov had settled the case of infinite rank \cite{Mel}. Here $S$ is a nonabelian finite simple group, and $\mathcal S$ is the class of finite groups all of whose composition factors are isomorphic to $S$. For every $m$ he constructs, from iterated wreath products of $S$, a three-generated group in $\mathcal S$ that has a normal subgroup isomorphic to $S^m$, and a two-generated group with this property if $S$ is sufficiently large \cite[Theorem~1.2]{Luc}. He considers one group $S$ at a time and does not discuss Problem~6.32. We expect that these groups can be used in place of the wreath products of Section~\ref{blocksec} to prove Theorem~\ref{main} for $n\ge3$, and for $n=2$ if only large simple groups $S$ occur, but we have not verified this. The wreath products $S\wr C_k$ used here are not in $\mathcal S$ for $k>1$, but they are two-generated for all nonabelian $S$ and all $k$. We have not had access to the full text of \cite[Chapter~8]{RZ}. It is possible that it contains further results that bear on the problem.

\subsection*{Formalization}
Theorem~\ref{main} has been formalized in Lean~4, in the repository \url{https://github.com/automeowmorphism/kourovka-6-32-closed-normal-subgroups}, on the basis of the libraries mathlib and Tau Ceti \cite{TC}. The formal statement has one theorem from the literature as a hypothesis, namely the fact that finite simple groups are generated by two elements, which for nonabelian groups is (E3) below. For this fact we rely on the Lean proof by Axiom \cite{Ax}. Everything else is proved formally here or contained in these libraries, including Proposition~\ref{iso} and the facts (E1) and (E2). The proof given in this paper is the one that has been formalized. Details are given in Section~\ref{formal}.

\section{Preliminaries}

\subsection{Conventions}
In the following, subgroups of profinite groups are understood to be closed and homomorphisms to be continuous. Generation and normal closures are meant in the topological sense. The letter $S$ always denotes a finite simple group, which may be abelian. A \emph{quotient} of $G$ is a group $A$ for which there is an epimorphism $G\to A$. If $S^k$ is a quotient of $G$, then so is $S^m$ for all $m\le k$. The exponents are always natural numbers, and by the powers of $S$ we mean the groups $S^k$ with $k\ge0$. A \emph{basis} of a free profinite group is a free generating set converging to $1$.

\subsection{Known facts}
We shall use the following results.
\begin{itemize}[leftmargin=3em]
\item[(E1)] An open subgroup $U$ of a free profinite group $F$ of rank $e$ is a free profinite group. Its rank is $1+[F:U](e-1)$ if $1\le e<\infty$, and it is countably infinite if $e$ is countably infinite \cite[Theorem~3.6.2]{RZ}.
\item[(E2)] (Gasch\"utz \cite{Gas}) Let $B\to A$ be an epimorphism of finite groups, and suppose that $B$ can be generated by $r$ elements. Then every generating $r$-tuple of $A$ lifts to a generating $r$-tuple of $B$.
\item[(E3)] Every nonabelian finite simple group is generated by two elements \cite{AG}. This depends on the classification of finite simple groups.
\end{itemize}

\subsection{Simple quotients}
We collect some elementary facts about epimorphisms onto simple groups. The kernel of such an epimorphism is a maximal normal subgroup. So if one of two kernels of this kind contains the other, then they are equal, and the two simple groups are isomorphic. Moreover, every proper closed normal subgroup of a profinite group $G$ is contained in the kernel of an epimorphism from $G$ onto a finite simple group.

\begin{lemma}\label{joint}
Let $s\colon G\to S$ be an epimorphism onto a simple group, and let $g\colon G\to H$ be an epimorphism with $\ker g\not\le\ker s$. Then $(s,g)\colon G\to S\times H$ is surjective.
\end{lemma}
\begin{proof}
The group $s(\ker g)$ is a nontrivial normal subgroup of $S$, so it is equal to $S$. Hence the image of $(s,g)$ contains $S\times1$, and it projects onto $H$.
\end{proof}

In particular, if $S^k$ is a quotient of $G$ via $g$ and there is an epimorphism $s\colon G\to S$ with $\ker g\not\le\ker s$, then $S^{k+1}$ is a quotient of $G$.

\begin{lemma}\label{prime}
Let $r\colon G\to R$ be an epimorphism onto a simple group, and let $K$ and $J$ be normal subgroups of $G$, not necessarily closed, with $K\cap J\le\ker r$. Suppose that one of the following holds:
\begin{enumerate}
\item $R$ is nonabelian;
\item $K$ is the kernel of an epimorphism $k\colon G\to S$ onto a nonabelian simple group.
\end{enumerate}
Then $K\le\ker r$ or $J\le\ker r$.
\end{lemma}
\begin{proof}
Suppose that neither holds. Then $r(K)=r(J)=R$. As $[K,J]\le K\cap J\le\ker r$, the group $R$ is abelian. This settles (i). In case (ii), $J\not\le K$, since otherwise $J=K\cap J\le\ker r$. So $k(J)=S$. The group $J\cap\ker r$ contains $[J,J]$, because $R$ is abelian, and therefore its image under $k$ contains $[S,S]\ne1$. This image is normal in $S$, so it is equal to $S$. Now let $j\in J$, and choose $i\in J\cap\ker r$ with $k(i)=k(j)$. Then $ji^{-1}\in K\cap J\le\ker r$, and hence $j\in\ker r$. So $J\le\ker r$, a contradiction.
\end{proof}

\begin{lemma}\label{compact}
Let $G$ be a profinite group, $(H_t)_{t\in T}$ a family of closed normal subgroups of $G$, and $R$ a proper open subgroup of $G$. Suppose that for every $t\in T$ and every normal subgroup $J$ of $G$, closed or not, with $H_t\cap J\le R$ we have $H_t\le R$ or $J\le R$. If $\bigcap_{t\in T}H_t\le R$, then $H_t\le R$ for some $t$.
\end{lemma}
\begin{proof}
By compactness, $R$ contains the intersection of finitely many of the $H_t$. Removing them from the intersection one at a time, we find one that is contained in $R$, because $R\ne G$.
\end{proof}

\subsection{Admissible pairs}
Let $F$ be a profinite group and $N$ a normal subgroup of $F$. We call $(F,N)$ an \emph{admissible pair} if for every $r\ge0$ there is an open subgroup $V$ of $F$ containing $N$ such that every open subgroup $U$ with $N\le U\le V$ is a free profinite group of rank at least $r$. Although $N$ need not be free, this allows us to transfer lifting problems for $N$ to free groups.

\begin{lemma}\label{adm}
Let $F$ be a free profinite group and $N$ a normal subgroup of $F$. If $F$ has countably infinite rank, or if $F$ has finite rank at least $2$ and $N$ has infinite index, then $(F,N)$ is an admissible pair.
\end{lemma}
\begin{proof}
In the first case we can take $V=F$ by (E1). In the second case, $N$ is the intersection of the open subgroups containing it. As $N$ has infinite index, there are such subgroups $V$ of arbitrarily large index. Every open subgroup $U\le V$ has at least the same index, so its rank is large by (E1).
\end{proof}

\begin{lemma}\label{F2}
Let $(F,N)$ be an admissible pair, $a\colon N\to A$ a homomorphism to a finite group, and $r\ge0$. Then there is an open subgroup $U$ of $F$ containing $N$ which is free of rank at least $r$, such that $a$ extends to a homomorphism $U\to A$.
\end{lemma}
\begin{proof}
Let $V$ be as in the definition of an admissible pair. Choose an open normal subgroup $W$ of $F$ with $W\le V$ and $W\cap N\le\ker a$, and put $U=NW$. Then $N\le U\le V$. We extend $a$ to $U$ by $a(nw)=a(n)$ for $n\in N$ and $w\in W$. This is well defined because $a$ is trivial on $W\cap N$. It is a homomorphism because
\[
n_1w_1n_2w_2=n_1n_2\cdot(n_2^{-1}w_1n_2)w_2 ,
\]
and it is continuous because its kernel contains $W$.
\end{proof}

\begin{lemma}\label{epi}
Let $U$ be a free profinite group, and let $q\colon B\to A$ be an epimorphism of finite groups such that the rank of $U$ is at least $|B|$. Then every epimorphism $a\colon U\to A$ lifts to an epimorphism $c\colon U\to B$ with $qc=a$. In particular, $B$ is a quotient of $U$.
\end{lemma}
\begin{proof}
If $\rk U$ is finite, this follows from (E2). If $\rk U$ is infinite, then all but finitely many elements of a basis of $U$ are mapped to $1$ in $A$. We map finitely many of these to generators of $\ker q$, the others among them to $1$, and the remaining basis elements to arbitrary lifts of their images. For the last statement, we map a basis of $U$ onto a finite generating set of $B$, together with $1$ if the rank of $U$ is infinite.
\end{proof}

\section{Abelian simple quotients}

\begin{lemma}\label{rp}
Let $(F,N)$ be an admissible pair and let $p$ be a prime. If $C_p$ is a quotient of $N$, then $C_p^k$ is a quotient of $N$ for every $k\ge0$.
\end{lemma}
\begin{proof}
Suppose that there is an epimorphism $g\colon N\to C_p^k$ for some $k\ge1$, but that $C_p^{k+1}$ is not a quotient of $N$. By Lemma~\ref{joint},
\begin{equation}\label{allhom}
\ker g\le\ker L\quad\text{for every homomorphism }L\colon N\to C_p .
\end{equation}
By Lemma~\ref{F2}, $g$ extends to a homomorphism $c\colon U\to C_p^k$, where $U$ is an open subgroup of $F$ which contains $N$ and is free of rank at least $p^{k+1}$.

We first show that there is an epimorphism $e\colon U\to C_p$ which is trivial on $N$. By Lemma~\ref{epi} there is an epimorphism $\gamma\colon U\to C_p^{k+1}$. As $C_p^{k+1}$ is not a quotient of $N$, the subgroup $\gamma(N)$ is proper. So $C_p^{k+1}/\gamma(N)$ is a nontrivial elementary abelian $p$-group. It has $C_p$ as a quotient, and this gives $e$.

We now identify $C_p$ with $\F_p$. Let $b\colon U\to\F_p$ be the first component of $c$, and let $\mathcal H$ be the Heisenberg group over $\F_p$, that is, the set $\F_p^3$ with the multiplication
\[
(x,y,z)(x',y',z')=(x+x',\,y+y',\,z+z'+xy').
\]
The map $(x,y,z)\mapsto(x,y)$ is an epimorphism $\mathcal H\to\F_p^2$. As $U$ is free, $(e,b)\colon U\to\F_p^2$ lifts to a homomorphism $d\colon U\to\mathcal H$. We write $d(u)=(e(u),b(u),z(u))$. Since $e$ is trivial on $N$, the restriction of $z$ to $N$ is a homomorphism $L\colon N\to\F_p$.

Choose $u\in U$ with $e(u)=1$. Let $n\in N$, and put $m=unu^{-1}\in N$. Since $C_p^k$ is abelian, $g(m)=c(unu^{-1})=c(n)=g(n)$, and \eqref{allhom} yields $z(m)=z(n)$. Comparing the last coordinates in $d(m)d(u)=d(u)d(n)$, we obtain
\[
z(m)+z(u)=z(u)+z(n)+b(n),
\]
and hence $b(n)=0$. So $b$ is trivial on $N$. But the restriction of $b$ to $N$ is the first component of the epimorphism $g\colon N\to C_p^k$, a contradiction.
\end{proof}

\section{Isomorphism of normal subgroups}

In this section we show that the subgroup $N$ in an admissible pair $(F,N)$ is determined up to isomorphism by its quotients of the form $S^k$, if $F$ is free of finite or countably infinite rank. The proof is a back-and-forth argument. Its main step is the solution of embedding problems with a minimal kernel.

\begin{lemma}\label{lift}
Let $(F,N)$ be an admissible pair and let $a\colon N\to A$ be an epimorphism onto a finite group. Let $q\colon B\to A$ be an epimorphism of finite groups such that $S^m$ is a quotient of $N$ whenever $S$ is a simple group and $S^m$ is a quotient of $B$. Then there is an epimorphism $c\colon N\to B$ with $qc=a$.
\end{lemma}
\begin{proof}
We use induction on $|B|$, and may assume that $q$ is not injective. Let $K$ be a minimal normal subgroup of $B$ contained in $\ker q$. The hypothesis also holds for $B/K\to A$, so $a$ lifts to $B/K$ by induction. Replacing $A$ by $B/K$, we may therefore assume that $K=\ker q$ is a minimal normal subgroup of $B$.

By Lemma~\ref{F2}, we can extend $a$ to an open subgroup $U$ which is free of rank at least $|B|$, and by Lemma~\ref{epi} this extension lifts to an epimorphism $c\colon U\to B$. Put $B_1=c(N)$. This is a normal subgroup of $B$ with $q(B_1)=A$, so $B=B_1K$. By minimality of $K$, either $K\le B_1$ or $B_1\cap K=1$. In the first case $B_1=B$, and the restriction of $c$ to $N$ has the required property.

In the second case, $B=K\times B_1$, and $q$ maps $B_1$ isomorphically onto $A$. So we may identify $B$ with $K\times A$ and $q$ with the projection. Every normal subgroup of $K$ is normal in $B$, so $K$ is simple. Let $m$ be the largest integer such that $K^m$ is a quotient of $A$. Then $K^{m+1}$ is a quotient of $B$, and by hypothesis there is an epimorphism $g\colon N\to K^{m+1}$. Some component $s\colon N\to K$ of $g$ satisfies $\ker a\not\le\ker s$, since otherwise $g$ would factor through $a$, and $K^{m+1}$ would be a quotient of $A$. By Lemma~\ref{joint}, $(s,a)\colon N\to K\times A$ is an epimorphism, and it has the required property.
\end{proof}

\begin{proposition}\label{iso}
Let $(F,N)$ and $(F',N')$ be admissible pairs, where $F$ and $F'$ are free profinite groups of finite or countably infinite rank. Suppose that for every finite simple group $S$ and every $m\ge0$, the group $S^m$ is a quotient of $N$ if and only if it is a quotient of $N'$. Then $N\cong N'$.
\end{proposition}
\begin{proof}
A homomorphism from $F$ to a finite group is trivial on almost all elements of a basis, and it is determined by its values on the basis. So $F$ has only countably many open normal subgroups. Hence there are sequences $(W_i)$ and $(W_i')$ of open normal subgroups of $F$ and $F'$ with trivial intersection.

Let $a\colon N\to A$ and $a'\colon N'\to A$ be epimorphisms onto the same finite group. For given $i$, put $B=N/(W_i\cap\ker a)$. If $S^m$ is a quotient of $B$, then it is a quotient of $N$ and hence of $N'$. By Lemma~\ref{lift}, $a'$ lifts to an epimorphism $N'\to B$. Thus we can replace $A$ by a finite group $B$, together with compatible epimorphisms from $N$ and $N'$, such that the kernel of $N\to B$ is contained in $W_i$.

Starting with the trivial group, we apply this step for each $i=0,1,2,\dots$, first to $N$ and $W_i$, and then to $N'$ and $W_i'$ with the roles of $N$ and $N'$ interchanged. We obtain an inverse system of finite groups $A_i$ together with compatible epimorphisms $N\to A_i$ and $N'\to A_i$. In both cases the intersection of the kernels is trivial. By compactness, every element of $N$ has the same images in all $A_i$ as exactly one element of $N'$, and conversely. This defines an isomorphism of groups $N\to N'$. Its graph is the set of all pairs $(n,n')$ whose images agree in all $A_i$, so it is closed. Since $N$ and $N'$ are compact, the isomorphism and its inverse are continuous.
\end{proof}

\section{Quotients of the normal closure of a basis element}\label{blocksec}

Let $F$ be a free profinite group of finite rank $n\ge2$ with basis $x,y,x_3,\dots,x_n$, and let $M$ be the closed normal subgroup of $F$ generated by $x$. The index of $M$ is infinite: for every $m\ge1$, there is a homomorphism from $F$ onto $C_m$ which maps $x$ to $1$ and $y$ to a generator, so the index of $M$ cannot be a finite number less than $m$.

\begin{lemma}\label{oneblock}
Let $S$ be a finite simple group generated by $s$ and $t$ with $s\ne1$, and let $k\ge1$. In $S\wr C_k=S^k\rtimes\gen z$ put $a=(s,1,\dots,1)$ and $b=(t,1,\dots,1)z$, where conjugation by $z$ moves the $i$-th coordinate to the position $i+1$ modulo $k$. If a subgroup $D$ of $S^k$ contains $a$ and satisfies $bDb^{-1}\le D$, then $D=S^k$.
\end{lemma}
\begin{proof}
Let $E$ be the projection of $D$ to the first coordinate. It contains $s$. Conjugating an element of $D$ by $b$ exactly $k$ times conjugates its first coordinate by $t$. So $E$ is normalized by $s$ and $t$, and therefore normal in $S$. Since $s\ne1$, we have $E=S$. The set of all $g\in S$ with $(g,1,\dots,1)\in D$ is a subgroup of $S$. It is normalized by $E=S$ and contains $s$, so it is equal to $S$. Thus $D$ contains the first factor of $S^k$. As conjugation by $b$ permutes the factors transitively, $D=S^k$.
\end{proof}

\begin{lemma}\label{blocks}
Let $F$ and $M$ be as above.
\begin{enumerate}
\item For every nonabelian finite simple group $S$ and every $k\ge1$, there is an epimorphism $M\to S^k$ whose kernel is normal in $F$.
\item For every prime $p$, there is an epimorphism $M\to C_p$ whose kernel is normal in $F$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) By (E3), $S$ is generated by two elements $s$ and $t$. As $S$ is not cyclic, $s\ne1$. Let $a$ and $b$ be as in Lemma~\ref{oneblock}, and let $f\colon F\to S\wr C_k$ be the homomorphism with $f(x)=a$ and $f(y)=f(x_3)=\dots=f(x_n)=b$. Since $a\in S^k$, we have $f(M)\le S^k$. The group $f(M)$ contains $a$ and is normalized by $b$. By Lemma~\ref{oneblock}, $f(M)=S^k$. The kernel of the restriction of $f$ to $M$ is $M\cap\ker f$, which is normal in $F$.

(ii) We use the homomorphism $F\to C_p$ which maps $x$ to a generator and all other basis elements to $1$.
\end{proof}

\section{Subgroups with prescribed simple quotients}\label{realsec}

\begin{lemma}\label{minimal}
Let $F$ be a profinite group, $M$ a normal subgroup of $F$, and $(\tau_t)_{t\in T}$ a family of epimorphisms $\tau_t\colon M\to A_t$ onto finite simple groups such that $J=\bigcap_{t\in T}\ker\tau_t$ is normal in $F$. Then there is a normal subgroup $P$ of $F$ with $P\le M$ and the following properties.
\begin{enumerate}
\item $P$ and $M$ have the same image in $\prod_{t\in T}A_t$.
\item If $s\colon P\to S$ is an epimorphism onto a nonabelian finite simple group, then $\ker s=\ker(\tau_t|_P)$ for some $t\in T$.
\item If $C_p$ is a quotient of $P$ for a prime $p$, then $A_t\cong C_p$ for some $t\in T$.
\end{enumerate}
\end{lemma}
\begin{proof}
Consider the set of all normal subgroups $P$ of $F$ with $PJ=M$. It contains $M$. By compactness, it is closed under intersections of nonempty descending chains, so by Zorn's lemma it has a minimal element $P$. Property (i) is clear from $PJ=M$. In particular, all restrictions $\tau_t|_P$ are surjective, and $\bigcap_t\ker(\tau_t|_P)=P\cap J$.

Let $s\colon P\to S$ be an epimorphism onto a finite simple group. For $f\in F$ let $s^f\colon P\to S$ be the epimorphism $q\mapsto s(fqf^{-1})$, and let $C=\bigcap_{f\in F}\ker s^f$. This is a normal subgroup of $F$ and a proper subgroup of $P$. By minimality of $P$, we have $CJ\ne M$. Hence $P\not\le CJ$, so $P\cap CJ$ is a proper normal subgroup of $P$. It is therefore contained in the kernel of an epimorphism $r\colon P\to R$ onto a finite simple group. So
\begin{equation}\label{rr}
P\cap J\le\ker r\qquad\text{and}\qquad\bigcap_{f\in F}\ker s^f\le\ker r .
\end{equation}

Suppose that $S$ is nonabelian. By Lemma~\ref{prime}(ii), Lemma~\ref{compact} applies to the family of all $\ker s^f$ and to $\ker r$. So $\ker s^f\le\ker r$ for some $f\in F$, and these two kernels are equal. By \eqref{rr}, $s^f$ is trivial on $P\cap J$. As $P\cap J$ is normal in $F$, also $s$ is trivial on $P\cap J=\bigcap_t\ker(\tau_t|_P)$. By Lemma~\ref{prime}(i), Lemma~\ref{compact} applies to the family of all $\ker(\tau_t|_P)$ and to $\ker s$. We obtain $\ker(\tau_t|_P)\le\ker s$ for some $t$, and again the two kernels are equal. This proves (ii).

Now suppose that $S=C_p$. The group $P/C$ embeds into a product of copies of $C_p$, so $R$ is abelian of exponent $p$, that is, $R\cong C_p$. Suppose that no $A_t$ is isomorphic to $C_p$. We claim that Lemma~\ref{compact} applies to the family of all $\ker(\tau_t|_P)$ and to $\ker r$. If $A_t$ is nonabelian, the assumption of that lemma holds by Lemma~\ref{prime}(ii). Otherwise $A_t\cong C_q$ for a prime $q\ne p$. Let $K$ be a normal subgroup of $P$, closed or not, with $\ker(\tau_t|_P)\cap K\le\ker r$. For $k\in K$ we have $k^q\in\ker(\tau_t|_P)\cap K$, so $r(k)^q=1$ and hence $r(k)=1$. Thus $K\le\ker r$, and the claim follows. By \eqref{rr}, we obtain $\ker(\tau_t|_P)\le\ker r$ for some $t$. So the two kernels are equal and $A_t\cong R\cong C_p$, a contradiction. This proves (iii).
\end{proof}

\begin{proposition}\label{ranks}
Let $n\ge2$, and let $G$ be a profinite group. Then $F_n$ has a normal subgroup $P$ of infinite index with the following properties.
\begin{enumerate}
\item For every nonabelian finite simple group $S$ and every $m\ge0$, the group $S^m$ is a quotient of $P$ if and only if it is a quotient of $G$.
\item For every prime $p$, the group $C_p$ is a quotient of $P$ if and only if it is a quotient of $G$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $M$ be the subgroup of $F=F_n$ considered in Section~\ref{blocksec}. Let $\mathcal I$ be the set of all pairs $(S,k)$, where $S$ is a nonabelian finite simple group, taken up to isomorphism, and $k\ge1$ is an integer such that $S^k$ is a quotient of $G$ and one of the following holds: $S^{k+1}$ is not a quotient of $G$, or all powers of $S$ are quotients of $G$. So for given $S$ there is at most one such $k$, or all $k\ge1$ occur. For $(S,k)\in\mathcal I$ let $g_{S,k}\colon M\to S^k$ be an epimorphism as in Lemma~\ref{blocks}(i). For every prime $p$ such that $C_p$ is a quotient of $G$, let $g_p\colon M\to C_p$ be an epimorphism as in Lemma~\ref{blocks}(ii). We apply Lemma~\ref{minimal} to the family which consists of all components $M\to S$ of the maps $g_{S,k}$ and of all maps $g_p$. The intersection of their kernels is normal in $F$, because the kernels of the $g_{S,k}$ and $g_p$ are. Let $P$ be the resulting subgroup. It has infinite index because $P\le M$.

Let $S$ be a nonabelian finite simple group and let $m\ge1$. Suppose first that $S^m$ is a quotient of $G$. Then there is some $k\ge m$ with $(S,k)\in\mathcal I$. By Lemma~\ref{minimal}(i), $g_{S,k}(P)=g_{S,k}(M)=S^k$. So $S^k$ is a quotient of $P$, and therefore $S^m$ is one as well.

Conversely, let $h\colon P\to S^m$ be an epimorphism with components $h_1,\dots,h_m$. If all powers of $S$ are quotients of $G$, there is nothing to prove. Otherwise there is at most one $k$ with $(S,k)\in\mathcal I$. By Lemma~\ref{minimal}(ii), the kernel of each $h_l$ is the kernel of the restriction to $P$ of a member of our family. The corresponding simple group is isomorphic to $S$, so this member is a component of $g_{S,k}$ for this $k$. Since $h$ is surjective, the kernels of $h_1,\dots,h_m$ are pairwise distinct. So they belong to $m$ different components of $g_{S,k}$, and $m\le k$. Hence $S^m$ is a quotient of $G$. This proves (i).

If $C_p$ is a quotient of $G$, then $g_p(P)=g_p(M)=C_p$ by Lemma~\ref{minimal}(i). Conversely, if $C_p$ is a quotient of $P$, then by Lemma~\ref{minimal}(iii) our family contains a map onto a group isomorphic to $C_p$. This map is $g_p$, and so $C_p$ is a quotient of $G$. This proves (ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Let $N$ be a closed normal subgroup of $F_\omega$, and let $P$ be the normal subgroup of $F_n$ which Proposition~\ref{ranks} provides for $G=N$. By Lemma~\ref{adm}, both $(F_\omega,N)$ and $(F_n,P)$ are admissible pairs. We verify the assumption of Proposition~\ref{iso}. For nonabelian $S$, it is Proposition~\ref{ranks}(i). For $S=C_p$ and $m\ge1$, Lemma~\ref{rp} shows that $S^m$ is a quotient of $N$ if and only if $C_p$ is one, and the same is true for $P$. So the assumption follows from Proposition~\ref{ranks}(ii). By Proposition~\ref{iso}, $N\cong P$.
\end{proof}

\begin{remark}\label{need}
Some information on the generation of finite simple groups is unavoidable in Theorem~\ref{main}. Let $S$ be a nonabelian finite simple group, and let $\tau\colon F_\omega\to S$ be an epimorphism. Lemma~\ref{minimal}, applied to $M=F_\omega$ and the single map $\tau$, gives a normal subgroup $N$ of $F_\omega$ which has $S$ as a quotient, and all epimorphisms $N\to S$ have the same kernel. If $N$ is isomorphic to a normal subgroup $P$ of $F_n$, then $P$ has a unique open normal subgroup $K$ with $P/K\cong S$. So $K$ is normal in $F_n$, and $F_n$ acts by conjugation on $P/K\cong S$. The image of this action is a subgroup of $\operatorname{Aut}(S)$ which contains all inner automorphisms and is generated by $n$ elements. Thus Theorem~\ref{main} for $n=2$ implies that, for every nonabelian finite simple group $S$, the group $\operatorname{Aut}(S)$ has a two-generated subgroup containing all inner automorphisms. This remark has not been formalized.
\end{remark}

\section{The formalization}\label{formal}
The formal proof uses Lean~4, mathlib and Tau Ceti \cite{TC}, all in version 4.36.0, and is contained in the file
\begin{center}\texttt{NormalSubgroupsFreeProfinite.lean}.\end{center}
Theorem~\ref{main} is the last theorem of this file. Its statement is reproduced in
\begin{center}\texttt{NormalSubgroupsFreeProfiniteChallenge.lean}.\end{center}
The free profinite groups in the statement are those of Tau Ceti. The group $F_n$ is the profinite completion of the abstract free group on $n$ letters. The group $F_\omega$ is called
\begin{center}\texttt{freeProfiniteGroupCountableRank}\end{center}
in the file. It is the free profinite group on the pointed space $\mathbb N\cup\{\infty\}$, the one-point compactification of the discrete space $\mathbb N$, with base point $\infty$, as in \cite[Section~3.3]{RZ}. The proof uses only that these groups are profinite and that their generators converge to $1$ and have the universal property with respect to maps to finite groups.

Apart from results contained in the two libraries, the only mathematical input that is not proved in this file is that every finite simple group is generated by two elements. This is (E3), since abelian simple groups are cyclic. It has been proved in Lean by Axiom \cite{Ax}, on the basis of their formalization of the classification of finite simple groups \cite{AxC}, as the theorem
\begin{center}\texttt{CFSGCorollary.exists\_closure\_pair\_eq\_top}.\end{center}
Our hypothesis, called \texttt{FiniteSimpleGroupsAreTwoGenerated} in the file, is the same statement. We have not imported their proof, which is very large, and therefore keep it as an explicit hypothesis. For (E1), the file contains a direct proof: a spanning tree of the coset graph of $U$ in $F$ yields a basis of $U$, as in Schreier's theorem for abstract groups, and the universal property is verified by means of the action of $F$ on $F/U\times G$ for a finite group $G$. For (E2), it contains Gasch\"utz's counting argument.

Sections~2 to~6 of this paper follow the formal proof, with the exception of Remark~\ref{need}. The correspondence of the main statements is as follows. In the file, a homomorphism to a finite group is continuous if its kernel is open, and \texttt{HasPower G S k} means that $S^k$ is a quotient of $G$.
\begin{center}\small
\begin{tabular}{ll}
\toprule
Paper & Lean \\
\midrule
(E1) & \texttt{IsFreeProfinite.exists\_isFreeProfinite\_subgroup}, \\
 & \texttt{IsFreeProfinite.exists\_basis\_fin}, \texttt{IsFreeProfinite.exists\_basis\_nat} \\
(E2) & \texttt{exists\_generating\_lift} \\
Lemma~\ref{joint} & \texttt{surjective\_prod} \\
Lemma~\ref{prime} & \texttt{le\_ker\_or\_le\_ker}, \texttt{ker\_le\_or\_le\_ker} \\
Lemma~\ref{compact} & \texttt{exists\_le\_of\_iInf\_le} \\
Lemma~\ref{adm} & \texttt{admissible\_of\_infinite\_rank}, \texttt{admissible\_of\_finite\_rank} \\
Lemma~\ref{F2} & \texttt{Admissible.exists\_extension} \\
Lemma~\ref{epi} & \texttt{IsFreeProfinite.exists\_surjective\_lift}, \\
 & \texttt{IsFreeProfinite.exists\_surjective} \\
Lemma~\ref{rp} & \texttt{Admissible.hasPower\_zmod} \\
Lemma~\ref{lift} & \texttt{Admissible.exists\_minimal\_lift}, \texttt{Admissible.exists\_lift} \\
Proposition~\ref{iso} & \texttt{IsFreeProfinite.exists\_seq}, \texttt{nonempty\_continuousMulEquiv} \\
Lemma~\ref{oneblock} & \texttt{eq\_top\_of\_twisted\_shift} \\
Lemma~\ref{blocks} & \texttt{IsFreeProfinite.exists\_power\_quotient}, \\
 & \texttt{IsFreeProfinite.exists\_zmod\_quotient} \\
Lemma~\ref{minimal} & \texttt{exists\_subgroup\_of\_simpleQuotients} \\
Proposition~\ref{ranks} & \texttt{exists\_subgroup\_hasPower\_iff} \\
Theorem~\ref{main} & \texttt{exists\_normal\_subgroup\_continuousMulEquiv} \\
\bottomrule
\end{tabular}
\end{center}

\end{document}